\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean Formalization of Myerson-Satterthwaite Impossibility for Continuous Bilateral Trade},
pdfauthor={Arthur Freitas Ramos; David Barros Hulak; Ruy J. G. B. de Queiroz},
pdfsubject={Exact statement and proof of a registered continuous bilateral-trade impossibility formalization},
pdfkeywords={Myerson-Satterthwaite, bilateral trade, Bayesian incentive compatibility, Lean 4, formal verification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\decl}[1]{{\small\nolinkurl{#1}}}
\newcommand{\source}[2]{\href{https://github.com/Arthur742Ramos/myerson-satterthwaite-lean/blob/f4dae9744e26a499679e4b8a7aeb9d82dd3f11ee/#1}{#2}}
\title[Myerson-Satterthwaite impossibility in Lean]{A Lean Formalization of Myerson-Satterthwaite Impossibility for Continuous Bilateral Trade}
\author{Arthur Freitas Ramos}
\author{David Barros Hulak}
\author{Ruy J. G. B. de Queiroz}
\thanks{Author ORCID identifiers: Arthur Freitas Ramos,
\href{https://orcid.org/0009-0003-3568-0325}{0009-0003-3568-0325};
David Barros Hulak,
\href{https://orcid.org/0009-0002-8056-1774}{0009-0002-8056-1774};
Ruy J. G. B. de Queiroz,
\href{https://orcid.org/0000-0003-1482-0977}{0000-0003-1482-0977}.}
\thanks{Copyright 2026 the authors. Licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.}
\date{October 1, 2026}
\begin{document}
\begin{abstract}
We present a source-grounded account of a Lean 4 formalization of the
Myerson-Satterthwaite impossibility theorem for continuous bilateral trade.
Buyer values and seller costs are independent, with atomless probability
measures supported on compact real intervals whose interiors overlap.
The model explicitly requires restricted Lebesgue measure to be absolutely
continuous with respect to each type measure, together with full support;
it does not require the type measures themselves to have densities.
Under allocation and transfer measurability and integrability conditions,
the registered theorem excludes the simultaneous satisfaction of
almost-sure ex post efficiency, Bayesian incentive compatibility at every
admissible type and report, interim individual rationality, and weak ex ante
budget balance. The proof derives envelope identities from incentive
inequalities, identifies the efficient allocation almost everywhere, and
uses a layer-cake representation to show that the required information
rents strictly exceed efficient surplus. We explain the analytic steps,
their Lean declarations, and the verification evidence for the exact
Palomar-registered source revision. This is an exposition of a classical
result and an existing formal artifact, without a claim of mathematical
novelty or formalization priority.
\end{abstract}
\maketitle
\raggedbottom

\section{Mathematical context and scope}

Myerson and Satterthwaite's bilateral-trade theorem concerns a buyer and a
seller who privately know their respective valuations for a single
indivisible object. Their 1983 paper characterizes incentive-compatible,
individually rational trading mechanisms and establishes an impossibility
of ex post efficient trade without outside subsidies under overlapping
independent type distributions \cite{myerson1983}. The present paper
explains the continuous-type impossibility result implemented in the Lean
repository \cite{ramos2026}, rather than the original paper's complete
characterization or its optimal-mechanism constructions.

The formal artifact uses Lean 4 \cite{lean4} and Mathlib
\cite{mathlib2020}. Its central declaration is
\decl{MS.Palomar.myersonSatterthwaite}. It is registered as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-09-26-000002&version=1}{Palomar entry PALOMAR-2026-09-26-000002, version 1}
\cite{palomar2026}. All implementation descriptions in this paper refer to
the registered commit, not to an evolving default branch.

The main mathematical obstruction is an accounting inequality. Incentive
compatibility forces interim utilities to accumulate information rents.
Efficiency fixes the associated interim trade probabilities. When type
intervals overlap, the sum of the resulting rent terms is strictly greater
than the expected efficient surplus. Individual rationality prevents the
mechanism from offsetting this excess by charging negative utility to its
boundary types, while weak ex ante budget balance prevents financing the
excess with an expected outside subsidy.

The formal proof makes explicit several conditions sometimes suppressed in
an informal statement: the direction of absolute continuity between
measures, sectionwise measurability and integrability, the almost-everywhere
meaning of efficiency, and the quantification of incentive constraints at
all types, including endpoints. These details determine what the checked
theorem says. Our contribution here is an auditable exposition of that
statement and its proof architecture. We do not infer priority from the
existence of a registry entry or claim that the development covers every
version of bilateral-trade impossibility.

\section{The exact model}
\label{sec:model}

\subsection{Types and distributions}

The buyer's value is $v\in I_B=[a_1,b_1]$ and the seller's cost is
$c\in I_S=[a_2,b_2]$. The source assumes
\begin{equation}\label{eq:overlap}
 a_1<b_1,\qquad a_2<b_2,\qquad a_2<b_1,\qquad a_1<b_2.
\end{equation}
Equivalently, both intervals are nondegenerate and
\begin{equation}\label{eq:lr}
 \ell=\max(a_1,a_2)<r=\min(b_1,b_2).
\end{equation}
The type measures $\mu$ and $\nu$ are probability measures on $\R$.
Independence is represented by the product measure
$\pi=\mu\otimes\nu$; it is built into the definitions of interim
expectations and not a separate correlation parameter. Both measures are
atomless, and their topological supports satisfy
\begin{equation}\label{eq:support}
 \operatorname{supp}\mu\subseteq I_B,
 \qquad \operatorname{supp}\nu\subseteq I_S.
\end{equation}
Writing $\lambda$ for Lebesgue measure, the exact domination assumptions are
\begin{equation}\label{eq:ac}
 \lambda|_{I_B}\ll\mu,
 \qquad \lambda|_{I_S}\ll\nu.
\end{equation}
Thus a $\mu$-null set is Lebesgue-null inside $I_B$, and a $\nu$-null set is
Lebesgue-null inside $I_S$. The direction in \eqref{eq:ac} is essential.
It does not assert $\mu\ll\lambda$ or $\nu\ll\lambda$.

The model also explicitly requires $\mu(O)>0$ for every open set $O$
meeting $(a_1,b_1)$, and similarly $\nu(O)>0$ whenever $O$ meets
$(a_2,b_2)$. These full-support clauses are retained in the formal model and
are used directly in the strict-positivity argument. As a mathematical
observation, \eqref{eq:ac} already implies these clauses: any such open
intersection has positive Lebesgue measure. Nevertheless, ordinary
topological full support alone is not a substitute for \eqref{eq:ac} in
the registered statement.

In particular, the theorem is not restricted to type measures possessing
densities. An atomless mixture of a positive-weight uniform distribution
on an interval and a singular probability measure on the same interval
can satisfy these conditions without being absolutely continuous with
respect to Lebesgue measure. This observation illustrates the assumptions;
the repository does not supply a formal construction of that example.

\subsection{Allocation, transfers, and interim quantities}

The direct mechanism consists of real-valued functions
$q,t_b,t_c:\R^2\to\R$. At a report pair $(v,c)$, $q(v,c)$ is the
probability of trade, $t_b(v,c)$ is the payment collected from the buyer,
and $t_c(v,c)$ is the payment delivered to the seller. Transfers may be
signed. On $I_B\times I_S$, the source requires $0\le q\le1$
pointwise. It assumes that $q$ is almost-everywhere strongly measurable
under $\pi$, and that each buyer section $q(v,\cdot)$ for $v\in I_B$ and
each seller section $q(\cdot,c)$ for $c\in I_S$ is almost-everywhere
strongly measurable under the respective opposing type measure.

Both transfers are integrable under $\pi$. In addition, every relevant
interim section is integrable: $t_b(v,\cdot)$ under $\nu$ for each
$v\in I_B$, and $t_c(\cdot,c)$ under $\mu$ for each $c\in I_S$.
These section hypotheses are stronger than merely having section
integrability for almost every type. They ensure that the all-type
incentive and participation inequalities use genuine finite integrals.
Allocation sections are integrable by their measurability, boundedness,
and the probability-measure assumptions.

The four global definitions in \source{MS/Defs.lean}{\decl{MS/Defs.lean}}
are the following Bochner integrals, with scalar values:
\begin{align}
 Q(v)&=\int q(v,c)\,d\nu(c),&
 R(c)&=\int q(v,c)\,d\mu(v),\label{eq:qr}\\
 U(v)&=\int\bigl(vq(v,c)-t_b(v,c)\bigr)\,d\nu(c),&
 W(c)&=\int\bigl(t_c(v,c)-cq(v,c)\bigr)\,d\mu(v).
 \label{eq:uw}
\end{align}
Their names are \decl{interimQ}, \decl{interimR}, \decl{interimU},
and \decl{interimW}. For an implementation instance \decl{D : MSData},
the corresponding derived definitions are \decl{D.Q}, \decl{D.R},
\decl{D.U}, and \decl{D.W}.

\subsection{Efficiency, incentives, participation, and budget}

Ex post efficiency is required almost surely on the two strict-order
regions:
\begin{equation}\label{eq:eff}
 q=1\quad\pi|_{\{c<v\}}\text{-a.e.},
 \qquad q=0\quad\pi|_{\{v<c\}}\text{-a.e.}
\end{equation}
The source does not impose pointwise efficiency at every report pair, nor
does it specify a tie rule. Atomlessness makes the diagonal
$\{(v,c):v=c\}$ $\pi$-null.

Bayesian incentive compatibility (BIC) is expressed as
\begin{align}
 U(v)&\ge U(v')+(v-v')Q(v')
       &&(v,v'\in I_B),\label{eq:bicb}\\
 W(c)&\ge W(c')+(c'-c)R(c')
       &&(c,c'\in I_S).\label{eq:bics}
\end{align}
The right side of \eqref{eq:bicb} is the expected utility of true type $v$
reporting $v'$; \eqref{eq:bics} has the analogous interpretation for the
seller. The quantifiers range over every true type and report in the
closed intervals, with no ordering restriction between them. These are
unilateral-deviation inequalities, not inequalities restricted to upward
or downward misreports. Dominant-strategy incentive compatibility is not
assumed.

Interim individual rationality (IR) and weak ex ante budget balance are
\begin{align}
 U(v)&\ge0\quad(v\in I_B),& W(c)&\ge0\quad(c\in I_S),\label{eq:ir}\\
 \E_\pi[t_c]&\le\E_\pi[t_b].&&\label{eq:bb}
\end{align}
The seller's utility is measured relative to retaining the object.
Equation \eqref{eq:bb} requires only nonnegative expected net receipts;
neither equality of transfers nor a pointwise no-deficit condition is
part of the hypothesis.

\begin{theorem}[Registered continuous bilateral-trade impossibility]
\label{thm:ms}
There are no intervals, probability measures, allocation, and transfers
satisfying all conditions in Section~\ref{sec:model}.
\end{theorem}

Precisely, \source{MS/Palomar.lean}{\decl{MS/Palomar.lean}} packages those
conditions as \decl{MS.IsModel}. The declaration
\decl{MS.Palomar.myersonSatterthwaite} takes $a_1,b_1,a_2,b_2,\mu,\nu,q,t_b,t_c$
and a proof of this proposition, and returns \decl{False}. Its proof
constructs an \decl{MSData} instance and applies
\decl{MSData.MS_impossible}.

\section{From incentive inequalities to envelope identities}
\label{sec:envelope}

The analytic work begins in
\source{MS/Envelope.lean}{\decl{MS/Envelope.lean}}. It derives the envelope
formulas rather than assuming differentiability of utility or allocation.

Adding the buyer's incentive inequalities for $(v,v')$ and $(v',v)$ gives
\[
 (v'-v)\bigl(Q(v')-Q(v)\bigr)\ge0.
\]
Consequently $Q$ is nondecreasing on $I_B$. The analogous argument makes
$R$ nonincreasing on $I_S$. These are
\decl{MSData.Q_mono} and \decl{MSData.R_anti}. The allocation bounds also
give $0\le Q,R\le1$ at all admissible types.

For $v<v'$, the two buyer constraints yield
\begin{equation}\label{eq:sandwich}
 (v'-v)Q(v)\le U(v')-U(v)\le(v'-v)Q(v').
\end{equation}
In particular, $|U(v')-U(v)|\le|v'-v|$. The seller's constraints similarly
give $|W(c')-W(c)|\le|c'-c|$. The source proves these bounds as
\decl{MSData.U_lip} and \decl{MSData.W_lip}, then obtains absolute
continuity of the utilities on their compact intervals.

The proof uses a general, private monotone-subgradient argument.
If $g$ is nondecreasing and
$f(x)\ge f(y)+(x-y)g(y)$, the difference quotient at a continuity point
$x$ of $g$ is squeezed between nearby values of $g$. It follows that
$f'(x)=g(x)$. A monotone function has at most countably many points of
discontinuity, so this derivative equality holds Lebesgue-almost
everywhere in the interior. Applying the fundamental theorem of calculus
for absolutely continuous functions gives the buyer formula; the seller
formula follows by using $-R$ as the nondecreasing subgradient.

\begin{proposition}[Envelope identities]
\label{prop:env}
For every $v\in I_B$ and $c\in I_S$,
\begin{align}
 U(v)&=U(a_1)+\int_{a_1}^{v}Q(t)\,dt,\label{eq:uenv}\\
 W(c)&=W(b_2)+\int_c^{b_2}R(t)\,dt.\label{eq:wenv}
\end{align}
\end{proposition}

The corresponding declarations are \decl{MSData.U_envelope} and
\decl{MSData.W_envelope}. The endpoint constants are not normalized to
zero. Their signs remain available for the final use of participation.

Define the expected rent terms
\begin{align}
 B&=\int_{a_1}^{b_1}Q(t)\,\mu([t,\infty))\,dt,\label{eq:b}\\
 C&=\int_{a_2}^{b_2}R(t)\,\nu(({-\infty},t])\,dt.\label{eq:c}
\end{align}
Integrating \eqref{eq:uenv} and \eqref{eq:wenv} against the type measures
and interchanging the resulting integrals gives
\begin{equation}\label{eq:expected-rents}
 \E_\mu[U]=U(a_1)+B,
 \qquad \E_\nu[W]=W(b_2)+C.
\end{equation}
These are \decl{MSData.EU_eq} and \decl{MSData.EW_eq}. Their formal proofs
establish the relevant joint integrability before using Fubini: bounded
interim allocations are integrated over finite intervals, and the
Lipschitz utilities are integrable on compact supports.

\section{Efficiency and the strict rent gap}
\label{sec:gap}

\subsection{Changing the almost-everywhere measure}

In \source{MS/Efficiency.lean}{\decl{MS/Efficiency.lean}},
\decl{MSData.diag_null} proves the nullity of ties by examining singleton
sections under the atomless seller measure. Combining this result with
\eqref{eq:eff} gives
\begin{equation}\label{eq:qindicator}
 q(v,c)=\ind_{\{c<v\}}\qquad\pi\text{-a.e.}
\end{equation}
This is \decl{MSData.q_ae_ind}.

Product-measure section arguments first show
$Q(t)=\nu(({-\infty},t))$ for $\mu$-almost every $t$, and
$R(t)=\mu((t,\infty))$ for $\nu$-almost every $t$.
The rent terms, however, are integrals with respect to Lebesgue measure in
$t$. This is exactly where \eqref{eq:ac} enters: its direction transfers
these equalities to Lebesgue-almost every $t$ on the corresponding
intervals. The declarations \decl{MSData.Q_ae} and \decl{MSData.R_ae}
state these latter equalities. Replacing \eqref{eq:ac} by the reverse
absolute-continuity assumption would not justify this step.

\subsection{A common tail product}

Define
\begin{equation}\label{eq:h}
 H(t)=\nu(({-\infty},t))\,\mu((t,\infty)).
\end{equation}
This is \decl{MSData.H}. It is measurable and satisfies $0\le H\le1$.
Atomlessness lets the proof interchange strict and weak threshold
inequalities. Therefore \eqref{eq:b} and \eqref{eq:c} become
\begin{equation}\label{eq:bch}
 B=\int_{a_1}^{b_1}H(t)\,dt,
 \qquad C=\int_{a_2}^{b_2}H(t)\,dt,
\end{equation}
as proved by \decl{MSData.B_eq} and \decl{MSData.C_eq}.

Let
\begin{equation}\label{eq:s}
 S=\E_\pi[(v-c)_+],\qquad (x)_+=\max(x,0).
\end{equation}
The definition is \decl{MSData.S}. For types in the support rectangle,
\[
 (v-c)_+=\int_{a_2}^{b_1}\ind_{\{c<t<v\}}\,dt.
\]
The formal proof of \decl{MSData.S_layercake} applies Fubini to this
bounded indicator on a finite product-measure space and uses independence
to factor its inner expectation. The resulting layer-cake formula is
\begin{equation}\label{eq:layercake}
 S=\int_{a_2}^{b_1}H(t)\,dt.
\end{equation}
The efficient allocation also gives
\begin{equation}\label{eq:effpayoff}
 \E_\pi[(v-c)q(v,c)]=S,
\end{equation}
which is \decl{MSData.eff_payoff}.

\begin{proposition}[Strict rent gap]
\label{prop:gap}
With $B,C,S$ as above and $\ell,r$ from \eqref{eq:lr},
\begin{equation}\label{eq:rentgap}
 B+C-S=\int_\ell^r H(t)\,dt>0.
\end{equation}
\end{proposition}

\begin{proof}
Support containment gives $H(t)=0$ for $t\le a_2$ and for $t\ge b_1$.
Thus the first integral in \eqref{eq:bch} can start at $\ell$, and the
second can end at $r$. Splitting the integrals at these endpoints shows
\[
 \int_\ell^{b_1}H+\int_{a_2}^{r}H-\int_{a_2}^{b_1}H
 =\int_\ell^r H.
\]
For $t\in(\ell,r)$, full support assigns positive seller probability to
costs strictly below $t$ and positive buyer probability to values strictly
above $t$. Hence $H(t)>0$ throughout that nonempty open interval. Since
$H$ is nonnegative and integrable, its integral there is strictly
positive.
\end{proof}

The positivity claim is \decl{MSData.H_pos}; the exported strict
inequality is \decl{MSData.BC_gt_S}. The equality in \eqref{eq:rentgap}
is established inside the latter proof as a local intermediate fact.
No density, hazard rate, or division by a density is needed in this
argument.

\section{The accounting contradiction}

\begin{proof}[Proof of Theorem~\ref{thm:ms}]
Product integrability and Fubini identify the expected interim utilities
with the expectations of the realized utilities in \eqref{eq:uw}.
Adding the buyer and seller identities, and using efficiency, gives
\begin{align}
 \E_\mu[U]+\E_\nu[W]
 &=\E_\pi[(v-c)q]-\bigl(\E_\pi[t_b]-\E_\pi[t_c]\bigr)\notag\\
 &=S-\bigl(\E_\pi[t_b]-\E_\pi[t_c]\bigr)\le S.\label{eq:accounting}
\end{align}
The last inequality is weak ex ante budget balance. On the other hand,
\eqref{eq:expected-rents} and endpoint IR imply
\[
 \E_\mu[U]+\E_\nu[W]
 =U(a_1)+W(b_2)+B+C\ge B+C>S,
\]
contradicting \eqref{eq:accounting}.
\end{proof}

This is the organization of \decl{MSData.MS_impossible} in
\source{MS/Main.lean}{\decl{MS/Main.lean}}. Before the accounting step,
the source derives integrability of $vq$, $cq$, the realized utilities,
and the transfer difference. Compact support bounds the type coordinates,
and the allocation range bounds $q$. The final contradiction uses only
$U(a_1)\ge0$ and $W(b_2)\ge0$ from the stronger all-type participation
hypotheses. The registered theorem nevertheless retains all-type interim
IR; a separate minimized-assumption theorem is not provided.

The same calculation displays the required expected subsidy for any
efficient BIC and interim-IR candidate if budget balance is dropped:
\begin{equation}\label{eq:subsidy}
 \E_\pi[t_c]-\E_\pi[t_b]
 =U(a_1)+W(b_2)+B+C-S
 \ge\int_\ell^r H(t)\,dt>0.
\end{equation}
This is an explanatory rearrangement of the proved identities, not a
separately exported subsidy theorem or a formal construction attaining
the lower bound.

\section{Formal organization and semantic boundaries}

The development separates mathematical data from its public registry
interface. \decl{MSData} is a structure containing the endpoints,
measures, rules, and hypotheses. The internal lemmas can therefore use a
single argument $D$ without repeatedly unpacking the entire model.
The public proposition \decl{MS.IsModel} expresses the same data as a
conjunction, while \decl{MS.Overlap} isolates the four interval
inequalities. The public impossibility theorem is a wrapper around the
internal contradiction.

The implementation has five substantive modules, totaling 1,441 lines at
the registered revision. \decl{MS/Defs.lean} supplies the model and
interim definitions. \decl{MS/Envelope.lean} derives monotonicity,
Lipschitz continuity, envelope formulas, and expected rents.
\decl{MS/Efficiency.lean} supplies the null-diagonal argument, efficient
interim allocations, layer-cake formula, and strict rent gap.
\decl{MS/Main.lean} performs the final accounting, and
\decl{MS/Palomar.lean} exposes the selected theorem. Appendix~\ref{app:guide}
gives a concise declaration map.

\subsection{Why integrability is explicit}

Mathlib's Bochner integral is a total operation, so an expression involving
an integral alone does not establish the analytic conditions expected in
economic notation. The product and section hypotheses prevent the model
from relying on the totalized integral's value for a nonintegrable
transfer. Bounded measurable allocation sections provide finite trade
probabilities; compact support then controls the value and cost terms.
The source repeatedly supplies integrability proofs when applying
linearity or Fubini, rather than treating these operations as unrestricted
algebraic rewrites.

Another important boundary is the coexistence of two notions of
almost-everywhere equality. Efficiency is expressed under $\pi$, whereas
the envelope and rent formulas use Lebesgue interval integrals.
The domination assumptions connect these notions only after taking
sections, as explained in Section~\ref{sec:gap}. Full support supplies
strict positivity, while atomlessness removes ties and the distinction
between open and closed threshold sets. These are distinct roles, even
though some distribution hypotheses logically imply others.

\subsection{What the theorem does not formalize}

The registered result concerns independent atomless types on finite,
overlapping intervals and real quasi-linear utilities. It does not
formalize correlated types, atomic or finite-discrete type models,
unbounded supports, risk aversion, multiple objects, or multiple traders.
It also does not establish the revelation principle, characterize all
implementable allocations, construct an optimal inefficient mechanism,
or prove attainability of the subsidy bound \eqref{eq:subsidy}.

The impossibility applies to randomized allocations because $q$ may take
any value in $[0,1]$ before efficiency is imposed. Its efficiency
requirement is almost sure, its incentive and participation constraints
are interim and all-type, and its budget constraint is ex ante and weak.
Pointwise efficient mechanisms or pointwise balanced mechanisms satisfying
the remaining hypotheses are included as stronger special cases; the
development does not independently formalize those implications.

\section{Artifact provenance and verification evidence}
\label{sec:verification}

\subsection{The registered revision}

The Palomar record \cite{palomar2026} identifies the repository
\decl{Arthur742Ramos/myerson-satterthwaite-lean}, with commit
\begin{center}
 \decl{f4dae9744e26a499679e4b8a7aeb9d82dd3f11ee}.
\end{center}
It records Lean \decl{v4.35.0-rc2} and Mathlib revision
\begin{center}
 \decl{065356127b1dc0016f66b7283ce0ce2c4055aa55}.
\end{center}
The committed \decl{lake-manifest.json} pins the dependencies.
The source repository and its metadata attribute the formalization to
Arthur Freitas Ramos and license the code under BSD-3-Clause. This
manuscript is distributed under CC BY 4.0; the two licenses govern
different artifacts.

\decl{Challenge.lean} declares the selected statement and six definitions
using only Mathlib imports. It contains one deliberate statement
\decl{sorry}, used as the target specification for comparison.
\decl{Solution.lean} imports the implementation, whose five substantive
modules contain no proof holes. The permitted axioms listed in the
registered comparator configuration are \decl{propext},
\decl{Classical.choice}, and \decl{Quot.sound}. The deliberate challenge
hole is not an implementation proof and is not presented as one.

\subsection{Historical checks and present inspection}

The registry's archived
\href{https://data.palomar-registry.org/evidence/PALOMAR-2026-09-26-000002-v1/cce3d9405c5f2c5820dffd591aabd7bf89f1763a04fe3cd3117f210cddc2604e/mechanical-report.json}{mechanical report}
has status \decl{pass}, stage \decl{complete}, and verification timestamp
2026-09-26 02:28:25 UTC. It records a successful solution build and
Comparator acceptance by the Lean default kernel, \decl{nanoda}, and
\decl{con-ron}. The associated
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/36211565961}{workflow run}
is linked in the record. These are historical verification results for
the pinned source, not newly executed checks performed for this paper.

For the present exposition, the pinned source files and archived report
were inspected. The downloaded challenge and solution SHA-256 values
match those in the registered record; the archived report's SHA-256 value
also matches its recorded digest. A fresh Lean compilation or Comparator
run was not performed during manuscript preparation. The present audit
supports the account of the source and its archived evidence; it does not
turn that archival evidence into a claim of fresh execution.

The record's automated review has outcome \decl{neutral} and specifically
warns that the \decl{MS.IsModel} docstring mentions positive densities
although the definition has the domination conditions \eqref{eq:ac}.
This paper follows the actual definition. The source's README and
formalization metadata also say that no density requirement is imposed.
Registration, mechanical checking, and review are distinct evidence;
none alone proves that an informal paraphrase faithfully states the
formal theorem.

\subsection{AI assistance}

The repository's \decl{formalization.yaml} reports AI assistance by
\decl{gpt-6-luna} through the Codex CLI for historical proof engineering.
OpenAI GPT-6.1 assisted with drafting this manuscript, inspecting the
registered source, organizing the proof exposition, and editorial and
consistency checks. AI assistance is not authorship, and the manuscript
authors are responsible for its claims. The registered mechanical
verification evidence concerns the formal artifact; it does not certify
this prose or imply that the authors independently checked every proof
step by hand.

\section{Conclusion}

The registered formalization proves a continuous bilateral-trade
impossibility under an explicit measure-theoretic model. Its proof
connects incentive inequalities to absolutely continuous utility
envelopes, then connects almost-sure efficiency to Lebesgue rent
integrals through the domination of Lebesgue measure by the type
measures. A positive overlap integral measures the excess of the forced
information rents over efficient surplus, yielding a contradiction with
participation and expected budget balance. The source and its archived
verification evidence make this argument inspectable at a fixed
revision, while the distinction between the formal statement and its
informal presentation remains part of the verification boundary.

\appendix
\section{Guide to the checked declarations}
\label{app:guide}

All names below have prefix \decl{MSData.} unless another prefix is shown.
The links point to files at the registered commit.

\begin{description}
\item[Model and interface.]
\source{MS/Defs.lean}{\decl{MSData}} stores all hypotheses.
\source{MS/Palomar.lean}{\decl{MS.IsModel}} is the public conjunction;
\decl{MS.Palomar.myersonSatterthwaite} returns \decl{False} from it.
\item[Envelope analysis.]
\source{MS/Envelope.lean}{\decl{Q_mono}, \decl{R_anti}, \decl{U_lip}, \decl{W_lip}}
derive monotonicity and Lipschitz bounds.
\decl{U_envelope}, \decl{W_envelope}, \decl{EU_eq}, and \decl{EW_eq}
give \eqref{eq:uenv}--\eqref{eq:expected-rents}.
\item[Efficiency and surplus.]
\source{MS/Efficiency.lean}{\decl{diag_null}, \decl{q_ae_ind}, \decl{Q_ae}, \decl{R_ae}}
identify efficient allocations and interim probabilities.
\decl{B_eq}, \decl{C_eq}, \decl{S_layercake}, and \decl{eff_payoff}
give \eqref{eq:bch}--\eqref{eq:effpayoff}.
\item[Strictness and contradiction.]
\source{MS/Efficiency.lean}{\decl{H_pos}, \decl{BC_gt_S}}
establish the positive rent gap.
\source{MS/Main.lean}{\decl{MS_impossible}} combines it with
expected-utility accounting and endpoint IR.
\end{description}

\section{A uniform-distribution illustration}

For independent uniform types on $[0,1]$, one has $H(t)=t(1-t)$ on that
interval. Therefore
\[
 S=\int_0^1 t(1-t)\,dt=\frac16,
 \qquad B=C=\frac16,
 \qquad B+C-S=\frac16.
\]
The expected rent requirements are twice the efficient surplus before
adding nonnegative endpoint utilities. Any efficient BIC and interim-IR
candidate under these assumptions must therefore have expected subsidy
at least $1/6$ by \eqref{eq:subsidy}. This calculation illustrates the
general proof; it is not an additional Lean theorem in the repository,
and it does not assert the construction of an attaining mechanism.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}